\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\usepackage{esint,bm,mathrsfs}
\DeclareMathOperator{\supp}{supp}

\title[Endpoint Bounds for Regular Polygon Multipliers]{Endpoint Bounds for Regular Polygon Multipliers}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Endpoint Bounds for Regular Polygon Multipliers},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We answer the strong endpoint question of Di Plinio and Parissis. For the characteristic multiplier of an inscribed regular $N$-gon in the plane, the $L^p\to L^p$ norm is comparable to $\log(2+N)$ at both $p=4$ and $p=4/3$, uniformly over rotations.
\end{abstract}
\maketitle

\section{Introduction}
Let $P_N$ be a regular $N$-gon inscribed in the unit circle. Use inverse Fourier phase $2\pi i x\cdot\xi$, write $T_m$ for the multiplier with symbol $m$, and put $T_N=T_{\ind_{P_N}}$. The directional square function estimates in \cite{A} address the interior range. Di Plinio and Parissis \cite[Section 7.1(iii)]{DP} ask for the strong endpoint.
\begin{theorem}
There are absolute constants $c,C>0$ such that for $N\ge3$
\[
 c\log(2+N)\le\|T_N\|_{4\to4}=\|T_N\|_{4/3\to4/3}\le C\log(2+N).
\]
\end{theorem}
The mollified disc estimate of Carbery and Seeger \cite{CS} controls a smooth interior term. For the remaining boundary layer we cut the upper chain into vertical strips between successive vertices. Only one oblique half-space is needed on each strip. The main estimate below combines that cut with smoothing before taking a square function.

\section{Rotating localized multipliers}
Let $n_\theta=(\cos\theta,\sin\theta)$ and $t_\theta=(-\sin\theta,\cos\theta)$. For widths $\lambda,\mu>0$ and real even smooth compactly supported cutoffs $\beta,\gamma$ define
\[
 B_\theta(\xi)=\beta(t_\theta\cdot\xi/\lambda)\gamma(n_\theta\cdot\xi/\mu),\quad
 z_\theta(u,v)=u t_\theta/\lambda+v n_\theta/\mu.
\]
Use $B_\theta$ also for its operator. Let $H_\theta$ have multiplier $-i\operatorname{sgn}(n_\theta\cdot\xi)$. For $M$ angles in circular order abbreviate the indices by $j$ and put $L_M=\log(2+M)$.
\begin{lemma}
For $S_j=B_j$ or $H_j B_j$,
\[
 \|\sup_j |(S_j h)(\cdot-z_j(u,v))|\|_2
 \lesssim(1+|u|+|v|)L_M\|h\|_2 .
\]
With $P_j(z)=\lambda\mu(1+\lambda|z\cdot t_j|+\mu|z\cdot n_j|)^{-6}$ we also have
$\|\sup_j P_j*|S_j h|\|_2\lesssim L_M\|h\|_2$.
\end{lemma}
\begin{proof}
At fixed frequency put $X_\theta=t_\theta\cdot\xi/\lambda$, $Y_\theta=n_\theta\cdot\xi/\mu$. The multiplier
\[
 m_\theta(\xi)=\beta(X_\theta)\gamma(Y_\theta)e^{-2\pi i(uX_\theta+vY_\theta)}
\]
has variation $O(1+|u|+|v|)$ over a turn. Indeed each coordinate is monotone on a bounded number of intervals. On each, the cutoff derivative integrates to at most its $L^1$ norm after substitution. On the support, the integral of $|X_\theta'|$ or $|Y_\theta'|$ is bounded by the corresponding support diameter. The sign multiplier adds at most two jumps for $\xi\ne0$, each of size at most $2\|\beta\|_\infty\|\gamma\|_\infty$. At zero frequency it is constant.

Let $T_j$ have the translated symbol $m_j$ (including the sign when needed), and pad the list by repeating its final entry until the number of increments is a power of two. Put $D_j=T_{j+1}-T_j$. For a dyadic block $B=[a_B,b_B)$ of integer indices set $D_B=\sum_{j\in B}D_j$. The binary expansion of $j-1$ partitions $[1,j)$ into aligned blocks, at most one of each size, using the grid based at $1$. Thus
\[
 \sup_j|T_jh|\le|T_1h|+
 \sum_{\ell\ge0}\left(\sum_{|B|=2^\ell}|D_Bh|^2\right)^{1/2}.
\]
The inner sum ranges over all aligned blocks of that size, so the estimate holds even when the maximizing index depends on $x$. After squaring and integrating each square function separately, Plancherel identifies its squared norm with
\[
 \int |\widehat h(\xi)|^2\sum_{|B|=2^\ell}
 |m_{b_B}(\xi)-m_{a_B}(\xi)|^2\,d\xi .
\]
At each frequency the blocks of one size have disjoint increments, so with $m_j$ denoting the translated symbols and $a_B,b_B$ the endpoints of a block,
\[
 \sum_B|m_{b_B}(\xi)-m_{a_B}(\xi)|^2
 \le\Big(\sum_B|m_{b_B}(\xi)-m_{a_B}(\xi)|\Big)^2
 \le\operatorname{TV}_\theta(m_\theta(\xi))^2.
\] Plancherel gives the claimed cost per size and there are $O(L_M)$ sizes. For the convolution substitute $z=z_j(u,v)$ and apply Minkowski, using the finite first moment of $(1+|u|+|v|)^{-6}$.
\end{proof}

\section{A square estimate for half-space cuts}
Suppose $A_j$ are smooth multipliers supported on rectangles centered at $c_j$ with semi-widths $C_0\lambda,C_0\mu$ along $t_j,n_j$, with kernels bounded by $C_1P_j$. Write $R_j$ for the projection onto $(\xi-c_j)\cdot n_j\le0$.
\begin{proposition}
Uniformly in the centers and widths,
\[
 \Big\|\Big(\sum_j|R_j A_jX_j|^2\Big)^{1/2}\Big\|_4
 \lesssim L_M\Big\|\Big(\sum_j|X_j|^2\Big)^{1/2}\Big\|_4 .
\]
\end{proposition}
\begin{proof}
Let $Y_j=e^{-2\pi i c_j\cdot x}A_jX_j$, $Q_j=H_jY_j$ and let $E,F$ denote the $L^4(\ell^2)$ norms of $X,Q$. Products of $Y_j,Q_j$ with their conjugates have Fourier support in the doubled rectangle centered at zero. This follows by convolution of compactly supported Fourier distributions, and all products belong to $L^2$. Choose $B_j$ equal to one there. Thus we may replace any dual test $h$ in such pairings by $B_jh$.

Cauchy--Schwarz gives $|Y_j|^2\lesssim P_j*|X_j|^2$. For nonnegative $h$ of unit $L^2$ norm and $w_j=|H_j B_j h|$, the lemma implies
\[
 \sum_j\int |Y_j|^2(h+w_j)
 \lesssim E^2\|\sup_j P_j*(|B_jh|+w_j)\|_2\lesssim L_M E^2,\qquad
 \sum_j\int |Q_j|^2 w_j\lesssim L_M F^2.
\]
For the last estimate use zero translation. The polarized Cotlar identity on lines gives
\[
 |Q_j|^2=|Y_j|^2+H_j(Y_j\overline{Q_j}+\overline{Y_j}Q_j).
\]
Indeed $H_j\overline{Y_j}=\overline{Q_j}$. For $m_j(\xi)=-i\operatorname{sgn}(n_j\cdot\xi)$, splitting into equal and opposite signs gives, off the two null hyperplanes,
\[
 m_j(\eta+\zeta)(m_j(\eta)+m_j(\zeta))=m_j(\eta)m_j(\zeta)-1 .
\]
Convolution proves the formula for Schwartz data, and $L^4$ boundedness and density give the identity in $L^2$. Pair with $h$ and use skew-adjointness. Localization of the mixed products replaces $H_j h$ by $H_j B_j h$. The mixed term satisfies
\[
\begin{aligned}
 2\sum_j\int |Y_j Q_j|w_j
 &\le 2\left(\sum_j\int |Y_j|^2w_j\right)^{1/2}
         \left(\sum_j\int |Q_j|^2w_j\right)^{1/2}\\
 &\lesssim L_M EF .
\end{aligned}
\]
Taking the supremum over $h$ on the left of the paired identity gives $F^2$ by duality. Thus $F^2\le C L_M(E^2+EF)$. Absorb $CL_M EF\le F^2/2+C^2L_M^2E^2/2$ to obtain $F\lesssim L_M E$. The first test estimate by itself gives $\|Y\|_{L^4(\ell^2)}\lesssim\sqrt{L_M}E$. Demodulation converts the half-space cut to $(I-iH_j)/2$, since $(1-i(-i\operatorname{sgn}(n_j\cdot\xi)))/2=\ind_{\{n_j\cdot\xi<0\}}$ almost everywhere. This proves the result.
\end{proof}

\section{The polygonal boundary layer}
Take $\delta=N^{-1}$, $a=\cos(\pi/N)$ and assume $N$ large. Use the smooth radial disc regularization of \cite[Theorem 1.1]{CS} at relative width $\delta^2$ and radius $1-10\delta^2$, with transition within relative distance $\delta^2/2$. Its symbol $h$ equals one below $1-11\delta^2$, vanishes above $1-9\delta^2<a$, and $\|T_h\|_{4\to4}\lesssim\log N$ by dilation. Since $a=\cos(\pi\delta)\ge1-\pi^2\delta^2/2>1-9\delta^2$, we have $\supp h\subset\{|\xi|<a\}\subset P_N$. For smooth compactly supported $\psi$ equal to one on $[-11,0]$, put
\[
 \chi(\xi)=(1-h(\xi))\psi((|\xi|-1)/\delta^2),\qquad
 \ind_{P_N}=h+\ind_{P_N}\chi .
\]
The radial profile has uniformly bounded derivatives in the rescaled variable.

Use finitely many fixed smooth patches $Q$ covering the annulus, rotating each to an upper arc with $|\xi_1|<1/2$ and $\xi_2$ bounded below by a positive constant. Project the upper edges meeting this range to horizontal intervals $I_j$. These have disjoint interiors and lengths $2\sin(\pi/N)|n_{j,2}|\asymp\delta$ for outward normals $n_j$. The lower chain lies below zero, so within the strip membership is precisely $\xi\cdot n_j\le a$. Let $X_j$ be the sharp $\xi_1$-interval projection of $Qf$. Let $g$ denote the output of the smooth patch multiplier $Q$. For fixed $x_2$ the operators defining $X_j$ are the one-dimensional interval projections in $x_1$. Rubio de Francia's inequality \cite{R} applies since the intervals have disjoint interiors and $4\ge2$. Integrating its fourth power in the other variable gives
\[
 \int_{\R}\int_{\R}\Big(\sum_j|X_j(x_1,x_2)|^2\Big)^2dx_1dx_2
 \lesssim \int_{\R^2}|g(x)|^4\,dx\lesssim\|f\|_4^4 .
\]
The last step uses the $L^1$ norm of the inverse transform of the fixed smooth symbol. Rotation preserves this norm.

On this strip inside the annulus the angle from $n_j$ is $O(\delta)$, by bounded derivative of the inverse horizontal coordinate on the arc and the midpoint $a n_j$. Thus $|\xi\cdot t_j|\lesssim\delta$, $|\xi\cdot n_j-a|\lesssim\delta^2$. Multiply $\chi$ by fixed smooth cutoffs in these two normalized coordinates, equal to one on the indicated ranges, obtaining $A_j$. For $\xi=a n_j+\delta u t_j+\delta^2v n_j$,
\[
 (|\xi|-1)/\delta^2=((a^2-1)/\delta^2+2av+\delta^2v^2+u^2)/(|\xi|+1).
\]
On the support of the normalized cutoffs $u,v$ range over a fixed compact box. The quotient $(a^2-1)/\delta^2=-\sin^2(\pi\delta)/\delta^2$ is bounded and $|\xi|$ stays away from zero. Differentiating the displayed formula shows that the rescaled symbol
\[
 b_j(u,v)=A_j(a n_j+\delta u t_j+\delta^2v n_j)
\]
has bounded derivatives through order six, uniformly in the strip and $N$. Changing variables in Fourier inversion gives
\[
 \check A_j(x)=\delta^3 e^{2\pi ia n_j\cdot x}
 \check b_j(\delta x\cdot t_j,\delta^2 x\cdot n_j).
\]
If $(s,t)$ denotes the pair of rescaled spatial coordinates, multiplication by $(1+4\pi^2(s^2+t^2))^3$ on the inverse transform corresponds to applying $(1-\Delta)^3$ to $b_j$. The $L^1$ norm of this last function is bounded by the derivative estimates and the fixed support. Hence
\[
 |\check A_j(x)|\lesssim
 \delta^3(1+\delta|x\cdot t_j|+\delta^2|x\cdot n_j|)^{-6}.
\]
This is precisely the kernel hypothesis with $\lambda=\delta,\ \mu=\delta^2$. On the support of $X_j$ in the annulus the auxiliary cutoffs equal one. The strip boundaries have measure zero, so the sum of $G_j=R_j A_jX_j$ agrees with the boundary multiplier applied on the patch. The proposition gives
$\|G\|_{L^4(\ell^2)}\lesssim\log N\|f\|_4$.

\subsection*{Overlap of pairwise frequency sums}

To sum, write $\phi(x)=\sqrt{1-x^2}$. Each support lies over $I_j$ within $C\delta^2$ of this graph. For a fixed sum frequency $\zeta$ the two abscissae are $s\pm v$ in some order with $s=\zeta_1/2$, $v\ge0$, and
$|\phi(s+v)+\phi(s-v)-\zeta_2|\lesssim\delta^2$.
Since $\phi''\le-1$, the derivative of the sum in $v$ is at most $-2v$. Hence two permissible values satisfy $|v-v'|^2\le|v^2-v'^2|\lesssim\delta^2$. Thus the allowed $v$ lie in an interval of length $O(\delta)$, and each abscissa lies in one of two such intervals. Since the $I_j$ have disjoint interiors and lengths comparable to $\delta$, only $O(1)$ ordered pairs occur. Let $E_j$ be the indicated support of $\widehat G_j$. The Fourier transform of $G_jG_k$ vanishes off $E_j+E_k$. At a given $\zeta$ the overlap count allows Cauchy--Schwarz in at most a fixed number of indices, so
\[
 \left|\sum_{j,k}\widehat{G_jG_k}(\zeta)\right|^2
 \lesssim\sum_{j,k}|\widehat{G_jG_k}(\zeta)|^2.
\]
Applying Plancherel to the square of the sum gives
\[
 \left\|\sum_jG_j\right\|_4^4
 =\left\|\sum_{j,k}G_jG_k\right\|_2^2
 \lesssim\sum_{j,k}\|G_jG_k\|_2^2
 =\int\Big(\sum_j|G_j|^2\Big)^2 .
\]

This completes the upper bound after summing the fixed patches. Bounded $N$ follows from the product of half-space projections.

\section{A separated radial test}
Following the Bessel test in \cite[Section 2]{CS}, write $J_\nu^*(s)=J_\nu(2\pi s)$ and $f_L(s)=J_1^*(s)\ind_{[\sqrt L,L]}(s)$ in radial coordinates. The bound $|J_1^*(s)|\lesssim s^{-1/2}$ for $s\ge1$ gives by polar coordinates
\[
 \|f_L\|_4^4\lesssim\int_{\sqrt L}^L s^{-1}\,ds\lesssim\log L,\qquad
 \|f_L\|_1\lesssim\int_{\sqrt L}^L s^{1/2}\,ds\lesssim L^{3/2}.
\]
Integrating $e^{-2\pi i st\cos\theta}$ in the angular variable produces $2\pi J_0^*(st)$. Thus the radial Fourier transform integrates against $2\pi J_0^*(st)s\,ds$, and the same formula applies to inversion. Multiplication by the disc indicator restricts the inverse integral to $0\le t\le1$. For the unit disc $D$ the radial kernel with measure $s\,ds$ equals
\[
 (2\pi)^2\int_0^1 J_0^*(rt)J_0^*(st)t\,dt
 =2\pi\frac{sJ_1^*(s)J_0^*(r)-rJ_1^*(r)J_0^*(s)}{s^2-r^2}.
\]
To verify the quotient let $u(t)=J_0^*(rt)$ and $v(t)=J_0^*(st)$. Then $(tu')'=-(2\pi r)^2tu$, and $v$ satisfies the corresponding equation with $s$. Subtracting gives
\[
 [t(u'v-uv')]'=(2\pi)^2(s^2-r^2)tuv.
\]
The bracket vanishes at zero. At one use $u'(1)=-2\pi rJ_1^*(r)$ and $v'(1)=-2\pi sJ_1^*(s)$ to obtain the displayed formula. Inserting $f_L(s)s\,ds$ gives the two terms
\[
 2\pi J_0^*(r)\int_{\sqrt L}^L\frac{s^2 J_1^*(s)^2}{s^2-r^2}\,ds
 -2\pi rJ_1^*(r)\int_{\sqrt L}^L\frac{sJ_0^*(s)J_1^*(s)}{s^2-r^2}\,ds .
\] On $1\le r\le L^{1/4}$ the coefficient of $2\pi J_0^*(r)$ is at least $\int_{\sqrt L}^L J_1^*(s)^2\,ds\gtrsim\log L$. For the remaining integral $s\ge\sqrt L$ and $r\le L^{1/4}$ give
\[
 \int_{\sqrt L}^L\frac{s|J_0^*(s)J_1^*(s)|}{s^2-r^2}\,ds
 \lesssim\int_{\sqrt L}^L s^{-2}\,ds\lesssim L^{-1/2}.
\]
The other term is $O(r|J_1^*(r)|L^{-1/2})$, of $L^4$ norm $O(L^{-1/4})$ there. Also $\int_1^{L^{1/4}}|J_0^*(r)|^4r\,dr\gtrsim\log L$. Both logarithms follow from
$J_\nu^*(s)=\pi^{-1}s^{-1/2}\cos(2\pi s-\nu\pi/2-\pi/4)+O(s^{-3/2})$
and the positive periodic means of the even cosine powers. Indeed, if $b$ is one of these periodic functions and $\bar b$ its mean, the primitive of $b-\bar b$ is bounded. Integration by parts yields
\[
 \int_A^B b(s)\frac{ds}{s}=\bar b\log(B/A)+O(A^{-1})\qquad(B>A\ge1).
\]
The errors in $J_1^*(s)^2$ and $sJ_0^*(s)^4$ are both $O(s^{-2})$, so they contribute bounded integrals. For the second kernel term the fourth power of its norm is at most $CL^{-2}\int_1^{L^{1/4}}r^3\,dr=O(L^{-1})$. Thus the disc output on this region has norm at least $c(\log L)^{5/4}$.

Since $|D\setminus P_N|\lesssim N^{-2}$, Fourier inversion bounds the pointwise error by $CN^{-2}L^{3/2}$. Its norm on the region is $O(N^{-2}L^{13/8})$. Set $L=N$ and divide by the input norm. Small $N$ are covered by testing inside the polygon. Duality gives the other endpoint.\qed

\Needspace{12\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/endpoint-bounds-for-regular-polygon-multipliers}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the dyadic maximal estimate and the vector-valued half-space argument. The authors take full responsibility for the content of this paper.

\end{document}